\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{tikz}
\pdfmapfile{+lm.map}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F_2}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Cov}{Cov}

\DeclareMathOperator{\im}{im}
\title{Exact temporal independence and geometric memory\newline in a synchronous Langton-ant lattice gas}
\author{T. daesaka}
\date{Revised 29 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study the synchronous, parity-flipping multi-ant lattice gas in its stationary product measure, with fair binary scatterers and independently occupied directional channels of probability $p$. Conditioning on a scatterer history makes the particle transport a permutation, reducing the history probability to a binary incidence system. This yields a character-sum representation, an exact rank formula for half-filling entropy, and a cycle-factorized expression for temporally periodic states. For finite-support color characters, the one- and two-step correlation kernels are diagonal with eigenvalues $u^{m|A|}$ and $u^{2|\partial A|}$, respectively, where $u=1-2p$ and $m$ is the degree. At the third step, the square-lattice kernel has a nonzero off-diagonal entry $u^{12}(1-u^2)^4/16$ between opposite-edge pairs of a plaquette. Our central result is a sharp temporal independence threshold: at half filling any four consecutive color fields on $\Z^d$ ($d\ge2$) with non-reversing local permutations are mutually independent fair fields, whereas for the square-lattice quarter-turn rule five are not. An explicitly specified five-field moment has the exact all-density polynomial $(1+u^2)^8(1+3u^2)^4(1+u^4)^4(1+6u^2+u^4)^4/2^{32}$, derived by local factorization. Finally, the excess two-step covariance over an independent-refresh approximation has a low-density derivative equal to a sum of squared mixed color differences. For a frozen-loop count this reduces to the frequency of interacting reconnections, characterized by cycle membership and interlacement. All claims are finite-time or finite-volume identities, except the stated infinite-volume cylinder independence. No long-time diffusion limit is inferred.
\end{abstract}

\section{Introduction}
Deterministic walks through a binary environment provide simple examples of spatial memory and complex collective dynamics. Langton's cellular-automaton program \cite{langton} motivated a broad class of ant and turmite models. The four-channel synchronous multi-ant rule used here is not new: Chopard, Dupuis, Masselot, and Luthi explicitly described the version in which all incoming particles rotate according to the old color and that color changes precisely when their number is odd \cite[Sec.~2.7]{chopard}. Alternative updating and conflict-resolution policies can produce different collective behavior \cite{fates,belgacem}; statistical approaches to several Langton ants have also been discussed by Hamann, Schmickl, and Crailsheim \cite{hamann}. Fixed rotator environments and their connections to percolation and diffusion have an established literature \cite{cohenwang}. Our observable is different: the stationary \emph{temporal} dependence of a color field that is modified by many simultaneously moving particles.

The product measure at a single time does not imply that observations at distinct times are independent. In the companion study \cite{velocity}, exact velocity correlations and signed loop weights are computed for the same gas. That study uses the complementary color convention ($0$ denotes a positive turn there). Global color complementation preserves the dynamics of the channels and the fair equilibrium. Four-field independence makes the first four passive-tag turns conditionally fair, implying the vanishing of the lag-two and lag-four velocity correlations at half filling; the lag-six cancellation and later nonzero velocity values are separate results. The color-field threshold, not the velocity series, is our principal observable. Our aim is to characterize the first manifestations of such dependence and relate them to geometry. We first condition on a full color history and integrate out the particle occupations. The calculation uses standard binary linear algebra and Fourier analysis on the Boolean cube \cite{odonnell}; we do not claim novelty for those tools. The model-specific results are the sharp four-field independence threshold on the square lattice, the exact five-field correlation polynomial, the third-lag geometric mode coupling, and the relation between low-density memory and interlaced reconnections.

The finite-history formula in Section~\ref{sec:history} sets up a common representation of open and periodic trajectories. Sections~\ref{sec:kernels} and \ref{sec:sharp} derive the short-time structure and the sharp independence result. Section~\ref{sec:loops} connects the boundary kernel to loop observables. Section~\ref{sec:checks} describes reproducibility and the distinction between proofs, exact finite calculations, and statistical observations. We confine novelty claims to the explicitly derived results; the literature comparison is not an exhaustive priority certification.

\section{Dynamics and equilibrium}\label{sec:model}
Let $G$ be a connected finite $m$-regular undirected graph, with $V$ vertices and $m$ even. Each site has one incoming and one outgoing channel associated with each incident edge. Multiedges are allowed when stated; all geometry claims concerning cycles will use simple graphs. The color $B_t(x)\in\F$ specifies a bijection from incoming to outgoing channels. With directional occupations $n_t(z)\in\F$ on the $mV$ incoming states $z$, let $P_B$ be the permutation taking an incoming state to the next incoming state after the prescribed turn and streaming across the chosen edge. Thus
\begin{equation}
 M_t(x)=\bigoplus_{z:\,\operatorname{pos}(z)=x} n_t(z),\qquad
 B_{t+1}=B_t\oplus M_t,\qquad n_{t+1}=P_{B_t}n_t . \label{eq:update}
\end{equation}
For square-lattice coordinates let $e_i=(1,0),(0,1),(-1,0),(0,-1)$ in cyclic order, $i\in\Z/4\Z$. The label $i$ denotes the incoming velocity (the previous vertex is $x-e_i$). A bit $b=1$ turns left ($+1$), and $b=0$ turns right ($-1$): $R_b e_i=e_{i+2b-1}$. In particular, neither color permits immediate reversal. In the general no-reversal condition below, the outgoing edge must not be the incoming edge.

We use the equilibrium in which the $V$ colors are fair, all $mV$ occupations are Bernoulli($p$), and the variables are mutually independent. Here $\rho=mp$ and $u=1-2p$. This product measure is invariant: conditional on the color, the local rotation permutes independent identically distributed occupations; the rotated occupations are therefore independent of the old color. The local parity is unchanged by rotation, so XOR with that parity preserves the conditional fairness of the new color. The final streaming is also a permutation. The mapping is reversible, since inverse streaming, computation of the preserved local parity, inverse color flip and inverse rotation recover the old state. The same invariant law holds for finite cylinders on the infinite lattice by finite propagation. Half filling means $p=1/2$, not merely fair colors.

Write $\chi_A(B)=(-1)^{\bigoplus_{x\in A} B(x)}$ for the color Walsh characters, with $A$ a set of vertices (finite support in the infinite system). For a finite graph these form an orthonormal basis in the fair-color law. Denote
\[
 K_k f(B)=\E[f(B_{t+k})\mid B_t=B],\qquad
 \mathcal M_k(A,C)=\E[\chi_A(B_t)\chi_C(B_{t+k})].
\]
The operators $K_k$ are conditional expectation operators at stationarity; the notation does not assume a Markov semigroup for the marginal color process.

\section{A common space-time incidence representation}\label{sec:history}
Fix $T\geq 1$ and a proposed color history $b=(b_0,\ldots,b_T)$ on a finite graph. Define the transport of each initial channel label by
\[
 U_0=\mathrm{id},\qquad U_t=P_{b_{t-1}}\cdots P_{b_0}.
\]
These permutations do not depend on whether the channel label is occupied. Let $H_b$ be the binary $TV\times mV$ incidence matrix of the resulting paths and let $\delta_b$ be the prescribed flip record:
\begin{equation}
 H_b[(t,x),z]=\ind_{\operatorname{pos}(U_tz)=x},\qquad
 \delta_b(t,x)=b_{t+1}(x)\oplus b_t(x),\quad 0\leq t<T.\label{eq:incidence}
\end{equation}
In the following, transposes, products involving binary matrices, and dot products in signs are evaluated over $\F$, while $\abs{v}$ for a binary vector is its Hamming weight.

\begin{theorem}[Finite-history characteristic sum]\label{thm:history}
The proposed history occurs for initial occupation $n_0$ and initial color $b_0$ if and only if $H_b n_0=\delta_b$. Its probability at stationarity is
\begin{equation}
 W_p(b)=2^{-V-TV}\sum_{s\in\F^{TV}}
 (-1)^{s\cdot\delta_b}u^{\abs{H_b^\top s}} .\label{eq:W}
\end{equation}
At half filling, with $r_b=\rank H_b$, the probability is $2^{-V-r_b}$ if $\delta_b\in\im H_b$, and zero otherwise.
\end{theorem}
\begin{proof}
If the history occurs then channel transport is $U_t$ and the parity at $(t,x)$ is the corresponding row of $H_b n_0$. Conversely these row equations guarantee the prescribed next color from the prescribed current color and transported occupations, inductively establishing the history. Expand the indicator of $H_b n_0=\delta_b$ using binary character orthogonality,
\[
 \ind_{H_b n_0=\delta_b}=2^{-TV}\sum_s(-1)^{s\cdot(H_b n_0\oplus\delta_b)}.
\]
The Bernoulli occupation expectation factors over initial channel labels, each odd exponent giving $u$. The initial color has probability $2^{-V}$. At half filling every consistent linear constraint system has exactly $2^{mV-r_b}$ solutions, proving the rank formula.
\end{proof}
In \eqref{eq:W}, a channel label contributes only if it intersects the marked space-time cells $s$ an odd number of times. In particular, the half-filling sum retains only $H_b^\top s=0$ (with the convention $0^0=1$). This is a parity selection rule on entire transported paths, not a statement that unsupported individual gate weights are positive or that all signed contributions are cancelling pairs.

\begin{corollary}[Entropy and tags]\label{cor:entropy}
At half filling the Shannon entropy of the color history (in bits) is
\begin{equation}
 \mathcal H(B_0,\ldots,B_T)=V+\E[r_b]. \label{eq:entropy}
\end{equation}
Given the observed past colors, the conditional entropy of the next color field equals the rank increment when its flip rows are appended. Conditional on initial channel $z_0$ having occupation $j\in\{0,1\}$, the history formula \eqref{eq:W} holds with $u^{k}$ replaced termwise by $(-1)^{j\epsilon}u^{k-\epsilon}$, where $k=|H_b^\top s|$ and $\epsilon=(H_b^\top s)_{z_0}$.
\end{corollary}
\begin{proof}
For each realized history the negative log probability is $V+r_b$. After observing an initial segment, the initial occupations are uniform on the associated affine solution space. The next flip vector is a linear image of this space whose dimension is the rank increment, so its conditional law is uniform on that image. The tag formula follows by removing one independent Bernoulli factor from the occupation expectation and replacing it by its fixed sign.
\end{proof}
For a realization $b$, the tag follows $U_tz_0$ regardless of the occupation of its initial label. Hence arbitrary bounded finite-time tag observables, including a lifted displacement on a torus, are obtained by weighting deterministic paths with the tagged history probability. This is an exact representation, not an efficient general long-time algorithm. For $0<p<1$ both tag conditions are well defined; endpoint cases use a surviving condition or a one-sided limit.

For the infinite $d$-dimensional hypercubic lattice, this also gives a general information-capacity bound independent of the rank computation. If $K$ consecutive fields were mutually independent fair fields, their restriction to a box $\Lambda$ would require $K|\Lambda|$ bits. Finite propagation implies that this restriction is a function of the $(2d+1)|\Lambda'|$ initial bits in an enlargement of fixed thickness depending on $K$. Taking the box size to infinity gives $K\leq 2d+1$. This is only an upper bound; it need not be attained.

\subsection{Temporally periodic states}\label{sec:periodic}
Suppose $b_T=b_0$, and impose also $n_T=n_0$. Let $\mathcal C(U_T)$ be the set of cycles of the monodromy permutation. Write $\ell_\gamma$ for the size of a cycle and $c_\gamma(s)=\bigoplus_{z\in\gamma}(H_b^\top s)_z$.
\begin{theorem}[Periodic cycle sum]\label{thm:periodic}
The joint probability of the history $b$ and occupation recurrence is
\begin{equation}
 W_p^{\rm per}(b)=2^{-V-TV}\sum_s(-1)^{s\cdot\delta_b}
 \prod_{\gamma\in\mathcal C(U_T)}
 \left[(1-p)^{\ell_\gamma}+p^{\ell_\gamma}(-1)^{c_\gamma(s)}\right].\label{eq:per}
\end{equation}
Let $c=|\mathcal C(U_T)|$ and $\bar H_b$ have one column per cycle, given by the XOR of its columns in $H_b$. At half filling, \eqref{eq:per} is $2^{-V-mV+c-\rank\bar H_b}$ if $\delta_b\in\im\bar H_b$, and zero otherwise.
\end{theorem}
\begin{proof}
The equation $U_Tn_0=n_0$ requires occupation to be constant on each cycle. Its two possible values carry probability weights $(1-p)^{\ell_\gamma}$ and $p^{\ell_\gamma}$. Integrating the same character expansion as in Theorem~\ref{thm:history}, now cycle by cycle, yields \eqref{eq:per}. At half filling, all consistent assignments to the $c$ cycle variables are equally weighted by $2^{-mV}$, and there are $2^{c-\rank\bar H_b}$ of them.
\end{proof}
Changing a single color in a square-lattice time slice exchanges two disjoint pairs of opposite incoming channels; denote their product by $\tau$. With our permutation convention $P_{b_t'}=P_{b_t}\tau$, while other colors are unchanged. Thus $U_T'=U_T(U_t^{-1}\tau U_t)$. Multiplying a permutation by a transposition merges two cycles if its endpoints are in different cycles, and splits one cycle if they are in the same cycle. This gives a direct link between color flips and space-time reconnection. Both the monodromy and the incidence matrix can change under such a move, so cycle lengths by themselves are not a sufficient statistic for temporal memory. The identity \eqref{eq:per} applies only to periodic occupancy; \eqref{eq:W} does not impose periodicity.

\section{The first three color kernels}\label{sec:kernels}
\begin{proposition}[Volume and edge boundary]\label{prop:volume}
Let $\partial A$ denote the undirected edge boundary of $A$ (each parallel edge counted separately). Then
\begin{equation}
 \mathcal M_1(A,C)=\ind_{A=C}u^{m|A|},\qquad
 \mathcal M_2(A,C)=\ind_{A=C}u^{2|\partial A|}.\label{eq:volbd}
\end{equation}
The conditional law of $B_{t+1}$ given $B_t$ is obtained by independent site flips of probability $(1-u^m)/2$. The conditional law of $B_{t+2}$ given $B_t$ is obtained by independent edge flips of probability $(1-u^2)/2$, each selected edge flipping both endpoints.
\end{proposition}
\begin{proof}
After rotation at fixed initial color, let the occupied directed-edge variables have values $n_e$. They are independent Bernoulli($p$). The flip at time $t$ is the XOR of outgoing edge occupations at each tail (parity is unchanged by rotation); the next flip is the XOR of incoming occupations at each head after streaming. Thus the combined flip over the two steps is the sum, mod two, of edge incidences, and each undirected edge carries two independent opposite directions. Internal edges of $A$ cancel in its Walsh test. One-step parity expectation is $u^m$ per site, and two-step edge parity expectation is $u^2$ per boundary edge. The flip law in each case is independent of $B_t$, and orthogonality gives \eqref{eq:volbd}.
\end{proof}
For adjacent cells in $A$ and $0<|u|<1$, the boundary is strictly smaller than $m|A|$, so $K_2\neq K_1^2$. Even though each step is deterministic on the full state, the marginal color process is in general not Markov.

\begin{theorem}[Four-field character formula]\label{thm:four}
On the square lattice, for finite sets $S_0,S_1,S_2,S_3$, let $A=S_0$, $C=S_3$, $D=S_2\triangle S_3$, and $J=S_0\triangle S_1\triangle S_2\triangle S_3$. Set
\[
 w_{\pm}(x)=\sum_{i=0}^3\left(\ind_{A}(x-e_i)\oplus\ind_D(x)\oplus\ind_{C}(x+R_{\pm}e_i)\right),
\]
where $R_\pm$ turn by $\pm90^\circ$. Then
\begin{equation}
 \E\left[\prod_{t=0}^3\chi_{S_t}(B_t)\right]
 =\prod_x\frac{u^{w_-(x)}+(-1)^{\ind_J(x)}u^{w_+(x)}}2 .\label{eq:four}
\end{equation}
Here the bit convention is $B=0$ for $R_-$ and $B=1$ for $R_+$.
\end{theorem}
\begin{proof}
Work at middle time 1, where $B_1$ and $n_1$ are independent. The relations $B_0=B_1\oplus M_0$, $B_2=B_1\oplus M_1$, $B_3=B_1\oplus M_1\oplus M_2$ leave the color character $\chi_J(B_1)$. The three flip masks acting on an incoming label $(x,i)$ at time 1 are respectively the previous cell, the current cell, and the next cell determined by $B_1(x)$. Their XOR gives the displayed weight. Thus the conditional occupation expectation is a product of $u^{w_{B_1}(x)}$ and the remaining independent color average is the exact local factor specified above. For a degree-$m$ regular graph with fixed incoming channel labels, write $p_x(i)$ for the previous neighbor and $q_x(i,b)$ for the next neighbor after the local permutation at color $b$. More generally the same formula holds with
\[
 w_b(x)=\sum_{i=1}^m\bigl(\ind_A(p_x(i))\oplus\ind_D(x)\oplus\ind_C(q_x(i,b))\bigr).
\]
Both neighbor lists are permutations of the incident channels (counting distinct parallel edges separately), so the proof uses only invertible local scattering, streaming and the equilibrium product law. In the cubic lattice the previous neighbor is $x-e_i$ and the next neighbor is $x+R_b e_i$; immediate reversal is not needed for this formula, but is needed for the independence theorem below.
\end{proof}
In particular, $S_0=A,S_1=S_2=\varnothing,S_3=C$ gives the third-lag matrix. For $A=C$ on the square lattice the two weights coincide. Let $T_x(A)$ be the number of changes in the cyclic membership sequence of the four neighbors of $x$ in $A$ (0, 2, or 4). The resulting diagonal entry is
\begin{equation}
 \mathcal M_3(A,A)=u^{4|A|+\sum_x (1-2\ind_A(x))T_x(A)}.\label{eq:corners}
\end{equation}
Indeed, the past and future neighbor tests differ by a quarter turn of the cyclic sequence, and the central test complements the XOR inside $A$. The exponent therefore counts signed corner contributions rather than only volume or boundary.

\begin{proposition}[Plaquette mode transfer]\label{prop:domino}
For $A=\{(0,0),(0,1)\}$ and $C=\{(1,0),(1,1)\}$, the two opposite edges of one square,
\begin{equation}
 \mathcal M_3(A,C)=\frac{u^{12}(1-u^2)^4}{16},\qquad
 \mathcal M_1(A,C)=\mathcal M_2(A,C)=0.\label{eq:domino}
\end{equation}
\end{proposition}
\begin{proof}
Equation~\eqref{eq:four} has eight exterior factors $u$. At the four vertices of the plaquette, the pairs of weights $(w_+,w_-)$, in the order $(0,0),(0,1),(1,0),(1,1)$, are $(0,2),(2,0),(4,2),(2,4)$. Each is a difference of two powers divided by two. Their product is $u^4(1-u^2)^4/16$, including the cancelling signs. The first two entries vanish by Proposition~\ref{prop:volume}.
\end{proof}
There is a geometric restriction on this type of non-diagonal coupling. On a simple graph, let $A,C$ be disjoint two-vertex sets. For a nonzero third-lag entry each $x\in A\triangle C$ must have neighbors in both $A$ and $C$; otherwise one of the past/future masks is empty and the two turn choices give equal weights in the difference. Thus each pair forms an edge and the two pairs are joined by a complete matching of two edges (each of the four vertices has at least one cross-neighbor). These four edges form a 4-cycle. In the dual graph of the infinite square-faced hyperbolic tiling $\{4,q\}$, $q\geq5$, the faces have $q$ edges, degree 4, and no 4-cycle. To see the last property, a simple 4-cycle would bound a disk with $n$ interior vertices, $e\geq2n+4$ edges and $f=e-n-3$ faces; $qf=2e-4$ would require $(q-4)(n+1)\leq0$, impossible. Consequently the disjoint-two-pair component is zero there for either quarter-turn orientation in the cyclic order. This does not assert that all third-lag off-diagonal entries vanish on hyperbolic graphs or on finite quotients with short wrapping cycles.

\section{Sharp independence at half filling}\label{sec:sharp}
\begin{theorem}[Four consecutive independent fields]\label{thm:ind4}
On the infinite hypercubic lattice $\Z^d$, $d\geq2$, suppose both local permutations forbid immediate reversal and $p=1/2$. Then any four consecutive color fields are mutually independent fair Bernoulli fields, in the sense of all finite-dimensional cylinder marginals.
\end{theorem}
\begin{proof}
Use the general neighbor form of \eqref{eq:four}. At middle time 1, the three contributions to an incoming-channel mask at $x$ are the indicator of its previous neighbor in $S_0$, the constant mask $\ind_{S_2\triangle S_3}(x)\mathbf1$, and the indicator of its next neighbor in $S_3$. At $u=0$ every local mask must be identically zero for a nonzero term. The parity of its entries is the sum of the membership in $S_0\triangle S_3$ over all neighbors, since the degree $m=2d$ is even. For any finite nonempty set $Q=S_0\triangle S_3$, take a vertex of maximal first coordinate in $Q$ and its neighbor one step further in that coordinate; that neighbor has exactly one neighbor in $Q$. This contradicts zero parity. Hence $S_0=S_3$.

If this common set is nonempty, the same exterior vertex has a single entering channel marked by the previous-neighbor test and a single entering channel marked by the next-neighbor test. They are different for either local color because immediate reversal is forbidden. Their XOR has weight two and is neither zero nor the all-ones mask ($m\geq4$). Adding the central constant mask thus cannot make it zero. Therefore $S_0=S_3=\varnothing$. The remaining mask forces $S_2=\varnothing$, and the remaining fair-color character vanishes unless $S_1=\varnothing$. All nonconstant joint Walsh coefficients are zero, proving cylinder independence.
\end{proof}
The support assumption is essential: an entire finite torus has global parity constraints. The theorem concerns the half-filled stationary product ensemble and four consecutive times on the infinite lattice, interpreted through finite-support cylinder distributions. It neither asserts the same independence for arbitrary time spacings or other initial ensembles and densities, nor proves that four is the maximum in higher dimension. Sharpness is established below only for the square-lattice quarter-turn model.

\subsection{An explicit five-field correlation}\label{sec:witness}
For the remainder of this section consider the infinite square lattice and the quarter-turn rule. Write $F_t(E)=\chi_E(B_t)\chi_E(B_{t+1})=(-1)^{\bigoplus_{x\in E}M_t(x)}$. Define the following three sets in a $5\times5$ box:
\begin{align*}
 A={}&\{(0,1),(1,2),(1,4),(2,1),(2,3),(3,0),(3,2),(4,3)\},\\
 C={}&\{(0,3),(1,0),(1,2),(2,1),(2,3),(3,2),(3,4),(4,1)\},\\
 D={}&\{(0,2),(2,0),(2,4),(4,2)\}.
\end{align*}
All three sets are invariant under the quarter turn about $(2,2)$. The first two belong to the odd checkerboard class and the last to the even class. Figure~\ref{fig:support} depicts the sets separately.

\begin{figure}[htbp]
 \centering
 \begin{tikzpicture}[scale=0.55]
 \begin{scope}
 \draw[gray!65] (-0.5,-0.5) grid[step=1] (4.5,4.5);
 \foreach \x/\y in {0/1,1/2,1/4,2/1,2/3,3/0,3/2,4/3}{\fill[blue!65!black] (\x-0.42,\y-0.42) rectangle (\x+0.42,\y+0.42);}
 \node at (2,-1.1) {$A$ (time 0 flip)};
 \end{scope}
 \begin{scope}[xshift=6.5cm]
 \draw[gray!65] (-0.5,-0.5) grid[step=1] (4.5,4.5);
 \foreach \x/\y in {0/3,1/0,1/2,2/1,2/3,3/2,3/4,4/1}{\fill[teal!65!black] (\x-0.42,\y-0.42) rectangle (\x+0.42,\y+0.42);}
 \node at (2,-1.1) {$C$ (time 2 flip)};
 \end{scope}
 \begin{scope}[xshift=13cm]
 \draw[gray!65] (-0.5,-0.5) grid[step=1] (4.5,4.5);
 \foreach \x/\y in {0/2,2/0,2/4,4/2}{\fill[orange!80!black] (\x-0.42,\y-0.42) rectangle (\x+0.42,\y+0.42);}
 \node at (2,-1.1) {$D$ (time 3 flip)};
 \end{scope}
 \end{tikzpicture}
 \caption{Finite support of the five-field witness in Theorem~\ref{thm:five}. The bottom-left cell is $(0,0)$ in each panel; the first coordinate increases rightward. The products use the flip fields at times 0, 2 and 3, so they involve the five color times 0 through 4.}\label{fig:support}
\end{figure}

\begin{theorem}[Exact five-field polynomial]\label{thm:five}
For the three sets above,
\begin{equation}
 \mathcal P(p):=\E[F_0(A)F_2(C)F_3(D)]
 =\frac{(1+u^2)^8(1+3u^2)^4(1+u^4)^4(1+6u^2+u^4)^4}{2^{32}}.
 \label{eq:poly}
\end{equation}
In particular at half filling $\mathcal P(1/2)=2^{-32}$. Thus the maximum number of mutually independent consecutive color fields on the infinite square lattice at half filling is exactly four.
\end{theorem}
\begin{proof}
At middle time 1 consider an occupation label $(x,i)$, with incoming velocity $e_i$. Prescribe its first outgoing neighbor $y=x+R_{B_1(x)}e_i$ and the next neighbor $z=y+R_{B_2(y)}R_{B_1(x)}e_i$. The test mask on that label is
\[
 q(x,i)=\ind_A(x-e_i)\oplus\ind_C(y)\oplus\ind_D(z).
\]
The mask is identically zero at odd checkerboard sites $x$. Only $B_1$ on even sites and $B_2$ on odd sites enter the masks on even sites. These two middle color restrictions are jointly fair and independent of the occupations on the even sites at time 1: $B_2(y)=B_1(y)\oplus M_1(y)$ and $B_1$, $n_1$ are independent product fields. Thus
\[
 \mathcal P(p)=\E_{B_1\,\mathrm{even},\,B_2\,\mathrm{odd}}
 u^{\sum_{x,i} q(x,i)}.
\]
Integrate each $B_1(x)$ separately. The local factors are $f_x=(u^{w_0(x)}+u^{w_1(x)})/2$, where $w_b(x)=\sum_iq(x,i)$ at $B_1(x)=b$. There are exactly 20 nonconstant or nonunit factors, arranged in five fourfold rotation orbits. For the five representative positions, Table~\ref{tab:factor} lists their weights. It follows by inserting the two possible turns in the definition of $q$; all other positions give two zero weights. For clarity, the formula is valid at signed $u$; the final averaged polynomial depends only on $u^2$.
\begin{table}[htbp]
 \centering\small
 \begin{tabular}{@{}lll@{}}
 \toprule
 Position $x$ & $(w_0,w_1)$ & Middle-color variables $a,b,c,d$\\
 \midrule
 $(0,0)$ & $(2,0)$ & none\\
 $(0,2)$ & $(0,4)$ & none\\
 $(-1,1)$ & $(a+b,2-a+b)$ & $a=B_2(-1,2),\ b=B_2(0,1)$\\
 $(-1,3)$ & $(a+b,a+b)$ & $a=B_2(-1,2),\ b=B_2(0,3)$\\
 $(1,1)$ & $(a+b+c+d,2-a+b+c-d)$ & \begin{tabular}[t]{@{}l@{}}$a=B_2(0,1),\ b=B_2(1,0)$,\\$c=B_2(1,2),\ d=B_2(2,1)$\end{tabular}\\
 \bottomrule
 \end{tabular}
 \caption{Local factor weights for the five-field witness. All other active factors are obtained by rotating these rows about $(2,2)$; the corresponding color-variable coordinates rotate with the row.}\label{tab:factor}
\end{table}
The first two rows give four factors $(1+u^2)/2$ and four factors $(1+u^4)/2$. In the remaining rows, factor out each $u^{B_2(y)}$ appearing with the same exponent in both terms. The variables with opposite exponents occur in four disjoint singleton groups (the orbit of $a$ in row three) and four disjoint pairs (the orbit of $(a,d)$ in row five). Every one of these twelve variables has common exponent one after gathering all factors. The remaining four variables have common exponent two and never appear with opposite exponents. These statements follow directly from the rotations of the coordinates in Table~\ref{tab:factor}; the groups can also be listed explicitly by the certificate script. Hence the four remaining variables each contribute $(1+u^2)/2$, the four singleton groups each contribute
\[
 \E_a\left[\frac{u^{2a}+u^2}{2}\right]=(1+3u^2)/4,
\]
and the four pair groups each contribute
\[
 \E_{a,d}\left[\frac{u^{2(a+d)}+u^2}{2}\right]=(1+6u^2+u^4)/8 .
\]
Multiplication yields \eqref{eq:poly}, with denominator $2^{8+8+12+4}=2^{32}$. The five color-field characters of the observable are on sets $A,A,C,C\triangle D,D$, respectively; all are nonempty. Their product would have zero expectation for independent fair fields, contradicting \eqref{eq:poly} at $u=0$. Four-field independence follows from Theorem~\ref{thm:ind4}.
\end{proof}

The witness is a local five-time correlation, not a single-cell two-time autocorrelation or a velocity autocorrelation. Its tiny half-filling amplitude is not inferred from a noisy measurement. The sets were originally found by a finite Boolean support search; Table~\ref{tab:factor} and its factorization give a direct finite proof that does not depend on the solver. No claim is made that the spatial support or amplitude of the witness is globally minimal.

\subsection{Information deficit is local}
At $u=0$ the factor grouping also specifies a positive-probability event. The eight constant weight sites fix one $B_1$ bit each. The four remaining unary $B_2$ variables must be zero, all twelve other $B_2$ variables must be zero, and the eight singleton/pair factors fix their corresponding $B_1$ bits. The remaining four active rows of the fourth type have $w_0=w_1$ and impose no $B_1$ constraint. Explicitly, $E$ fixes $B_2=0$ at the orbit under quarter turns about $(2,2)$ of each of $(-1,2),(0,1),(1,0),(1,2)$ (16 distinct sites). It fixes $B_1=1$ at the orbit of $(0,0)$ and $B_1=0$ at the orbits of $(0,2),(-1,1),(1,1)$ (16 sites). This is read from the zero weights in Table~\ref{tab:factor}. All tested sites lie in the block $\{-1,\ldots,5\}^2$. Thus all masks vanish on an event $E$ specifying 16 middle colors at time 1 and 16 at time 2; the middle fields are independent, so $\Prb(E)=2^{-32}$. On $E$ the parity observable in Theorem~\ref{thm:five} equals $+1$ with certainty. Under an independent five-field reference law the same event has equal probability, but the parity remains fair, because the nontrivial characters at the two end times are independent of $E$. The relative entropy with respect to the independent reference is consequently at least $2^{-32}$ bits on a spatial $7\times7$ block containing all tests. Disjoint blocks and superadditivity of relative entropy with a product reference give an asymptotic per-site lower bound $2^{-32}/49$ bits for large boxes. Thus the failure of independence is not merely a finite-torus total-parity effect.

\section{Loop reconnections as a source of memory}\label{sec:loops}
We now return to finite graphs and study a scalar observable $g(B)$ depending only on the static color field, such as the number of cycles of $P_B$. This is a fixed-coordinate (Eulerian) observable rather than an observable of a moving tag. Let $\widehat g(A)$ be the Walsh coefficients of the centered observable. Write $G_k=\Cov(g(B_t),g(B_{t+k}))$ and $G_2^{\rm ind}$ for the covariance in the artificial scheme that independently applies the true one-step color kernel twice.

\begin{theorem}[Memory excess and mixed differences]\label{thm:gap}
For every real-valued $g$ on the finite color cube,
\begin{align}
 G_1 &=\sum_{A\ne\varnothing}|\widehat g(A)|^2u^{m|A|},\
 G_2 &=\sum_{A\ne\varnothing}|\widehat g(A)|^2u^{2|\partial A|},\
 G_2-G_2^{\rm ind}
 &=\sum_{A\ne\varnothing}|\widehat g(A)|^2u^{2|\partial A|}
 (1-u^{4e(A)})\notag\\
 &\geq0,\label{eq:gap}
\end{align}
where $e(A)$ counts the undirected edges with both endpoints in $A$. Let $B^x$ mean color inversion at $x$, and $\Delta_xg(B)=g(B^x)-g(B)$. For a simple graph the derivative of the memory excess at $p=0$ is
\begin{equation}
 \left.\frac{d}{dp}(G_2-G_2^{\rm ind})\right|_{p=0}
 =\frac12\sum_{\{x,y\}\in E(G)}\E[(\Delta_x\Delta_y g)^2].\label{eq:mixdiff}
\end{equation}
Here expectations on the right are over the fair static color measure.
\end{theorem}
\begin{proof}
Use Proposition~\ref{prop:volume} and Walsh orthogonality. In the independent scheme $K_1^2$ multiplies by $u^{2m|A|}$. Since $|\partial A|=m|A|-2e(A)$, subtracting gives \eqref{eq:gap}. Differentiation at $u=1$ with $du/dp=-2$ gives $8\sum_A e(A)|\widehat g(A)|^2$. The Walsh multiplier for $\Delta_x\Delta_y$ is $4\ind_{\{x,y\}\subset A}$, and Parseval gives \eqref{eq:mixdiff}. All sums are finite.
\end{proof}
In particular $-G_1'(0)=(m/2)\sum_x\E[(\Delta_x g)^2]$. The inequality in \eqref{eq:gap} concerns two-step covariances of the \emph{same} fixed color observable; no all-time inequality, spectral gap, or moving-tag comparison is inferred from it.

\subsection{Geometric interpretation for a loop count}
On a square torus of even side length $L\geq4$, the frozen rotation-streaming permutation $P_B$ preserves the two sectors $\kappa=x_1+x_2+i\bmod2$ on velocity labels. Fix one sector and let $g(B)$ be its number of cycles. Inverting the color at a site acts on this sector by a single transposition of the two opposite incoming channels occurring there. Thus $\Delta_x g=+1$ for splitting and $-1$ for merging. For adjacent sites $x,y$, let their disjoint transpositions be $(a,b)$ and $(c,d)$, respectively. We call the pair \emph{interacting} if it is of either of the following forms, in the original frozen permutation:
\begin{itemize}
 \item $a,b$ are on two different cycles, and $c,d$ join precisely the same two cycles;
 \item all four labels lie on one cycle and the two pairs alternate in its cyclic order.
\end{itemize}
In the first case the first merger changes the other merger into a split; in the second case the first split changes the other split into a merger. These are the only possibilities for the second transposition's endpoints to change their same-cycle status because of the first. Consequently $\Delta_x\Delta_y g=+2$ in the first case, $-2$ in the second case, and zero otherwise. This argument holds even if the cycles themselves are very long or wrap around the torus.

Let $I_L$ be the probability of interaction for a fair frozen color field and a uniform undirected nearest-neighbor edge in the chosen sector. The two sectors have equal $I_L$ by a translation shifting checkerboard parity. Since there are $V=L^2$ vertices and $2V$ edges, Theorem~\ref{thm:gap} gives
\begin{equation}
 -G_1'(0)=2V,\qquad -G_2'(0)=4V(1-I_L),\qquad
 \frac{-G_2'(0)}{-(G_2^{\rm ind})'(0)}=1-I_L.\label{eq:I}
\end{equation}
All derivatives are with respect to the directional occupation probability $p$; the ratio is the same under $\rho=4p$. This identifies the exact leading low-density correction to independent color refresh with two-switch interlacement or joint-cycle connectivity.

For comparison, the same local transposition gives an elementary identity for the static loop-size law. For a uniform site in the chosen sector, let $a,b$ be the shorter pair of positive cycle lengths before a merge, or after a split, ordered $a\leq b$, and denote their pooled probability law by $\pi_{a,b}$. Fair colors make flipping the site a measure-preserving involution, so merge and split have equal weight at each size pair. Selecting one of the two input channels at a uniform site is equivalent to selecting a uniform sector channel. Its loop length $\ell$ consequently has law
\[
 \Prb(\ell\in \cdot)=\sum_{a\leq b}\pi_{a,b}
 \left(\tfrac12\delta_{a+b}+\tfrac14\delta_a+\tfrac14\delta_b\right),
 \qquad \E\ell=\tfrac34\E_\pi(a+b).
\]
For an additive cycle observable $g_h(B)=\sum_\gamma h(\ell_\gamma)$ in this sector, the single-switch variance of the change is $\E_\pi[(h(a+b)-h(a)-h(b))^2]$. By contrast, the two-switch memory correction requires the joint connectivity information in \eqref{eq:mixdiff}. A size distribution alone is generally insufficient.

\section{Checks and finite-size observations}\label{sec:checks}
The algebraic statements above have proofs in the text. The following calculations provide reproducibility checks and quantify the loop interaction frequency, without replacing those proofs by numerical evidence.
\begin{itemize}
 \item For a two-vertex regular multigraph with four parallel edges, all 1024 physical initial states were enumerated. The open and periodic history formulas, half-filling ranks, entropy and occupied-tag weights were checked over all 5456 proposed color histories through $T=5$ (1364 with periodic color). As this graph has special short periods, we also checked 128 proposed histories of a $2\times2$ square torus ($T=1,\ldots,4$, 32 each), each against all $2^{16}$ initial occupancies. The audit includes realized and arbitrary histories, active-tag weights, and monodromy occupancy recurrence.
 \item A separate direct $2\times2$ torus enumeration of all $2^{20}$ states at each of $p=1/4$ and $p=1/2$ verifies all 768 pairs of Walsh indices across lags 1--3 per density. This uses the full update and compares with the local formulas, including the sign convention for $B$.
 \item For Theorem~\ref{thm:five}, independent integer variable elimination computed all polynomial coefficients, and a separate script validates the five local factor types and their rotated grouping without a Boolean solver (2592 local weight tests). The integer coefficient comparison confirms the analytic product. Physical simulation used 262144 independent middle states on a $12\times12$ torus for each of seven densities, giving 1835008 states in total. The finite causal support of the witness fits within that torus without overlaps; the largest absolute standardized residual relative to \eqref{eq:poly} was 1.047 in these samples. For instance at $p=.005$ the estimate was $.740334\pm .001313$, against the exact $.740860$. At half filling, $2^{-32}$ is far below this sampling resolution; the theorem, not the simulation, determines it.
 \item On a $4\times4$ torus the frozen sector cycle count was evaluated for every one of the 65536 color configurations. Its Walsh spectrum and direct differences independently yield $I_4=1417/4096$, $-G_1'(0)=32$, and $-G_2'(0)=2679/64$, exactly as in \eqref{eq:I}. This is a small-torus value, not the limit on large lattices. Whole-system parity conservation can also give a nonzero global mode at half filling in finite volume.
\end{itemize}

For larger tori the interaction criterion was tested with 32 independent fair color realizations for each $L=8,16,32,64,128,256,512$. In each field, the cycle identity and cyclic rank of every channel allow all edges in both sectors to be classified; this is 44,736,512 edge-sector candidates in total across 224 independent fields. In a separate direct recomputation at 4288 selected edges, both sector mixed differences were found to agree with the membership/interlacement criterion. Table~\ref{tab:interaction} gives pooled estimates over both sectors, with standard errors across the independent fields (not independent-edge standard errors). The large-$L$ observations suggest a limit near $0.235$, but finite-size data do not prove existence or an exact value of that limit.
\begin{table}[htbp]
 \centering
 \begin{tabular}{rrrr}
 \toprule
 $L$ & $\widehat I_L$ & standard error & $1-\widehat I_L$\\
 \midrule
 8   & .244263 & .009114 & .755737\\
 16  & .239838 & .003901 & .760162\\
 32  & .233932 & .001879 & .766068\\
 64  & .235237 & .001006 & .764763\\
 128 & .234659 & .000505 & .765341\\
 256 & .234688 & .000275 & .765312\\
 512 & .234600 & .000136 & .765400\\
 \bottomrule
 \end{tabular}
 \caption{Interacting adjacent reconnections in even square tori. By \eqref{eq:I}, the last column is the ratio of the leading low-density decay of the two-step loop-count covariance to its independent-refresh approximation. The uncertainty concerns estimates of $I_L$, not the exact identity.}\label{tab:interaction}
\end{table}

\begin{figure}[htbp]
 \centering
 \includegraphics[width=\linewidth]{repro/results/overview.png}
 \caption{Left: the exact five-field moment versus density $\rho=4p$ (logarithmic ordinate). Middle: comparison with direct physical-state simulation; error bars are standard errors over independent states, too large to determine the half-filling value. Right: the measured adjacent-switch interaction frequency as a function of square-torus size, with independent-field standard errors. The right panel is finite-size evidence only.}\label{fig:overview}
\end{figure}

\section{Discussion and limitations}
The incidence representation connects three effects. First, the even-crossing constraints determine the probability and entropy of a color history. Second, the one- and two-step Walsh kernels exhibit a volume-to-boundary change; at three steps, geometric corner contributions and plaquette-induced mixing make a diagonal scalar relaxation picture incomplete. Third, color inversions reconnect the very paths that define the incidence constraints. In the short-time limit the mixed difference identity makes this connection quantitative for loop counts. The sharp independence theorem and its witness isolate a finite, local breakdown of a product-in-time environment at half filling, despite exact stationarity of the one-time product state.

There are several distinct open problems. It is not known here how the independence interval first breaks in dimensions larger than two (beyond the bounds of four and $2d+1$ under the assumptions used). Nor do we establish the thermodynamic limit of the adjacent-switch frequency, the behavior of high-order mixed differences, or an efficient reduction of all history constraints to an irreducible memory expansion. In particular the finite-history sum grows rapidly with time and is not a summability proof for a physical memory kernel. No conclusion on the existence or value of the infinite-time diffusion coefficient follows from our finite-time equalities. The frozen square-lattice scatterers are closely related to the diagonal-mirror model, whose connection to percolation was studied by Ziff, Kong and Cohen \cite{ziff} and discussed by Kovchegov \cite{kovchegov}; equivalence of prescribed rotator and mirror walks on regular lattices has been established by Rechtman and Rechtman \cite{rechtman}. These results concern existing static or single-walker geometry. Our new observable is the dependence of the parity-flipping many-channel environment between times, and the mixed-difference interaction of adjacent switches. A rigorous sector-wise identification with a static mirror configuration and use of localization to control finite-volume boundary effects would be a natural route to the limit of the adjacent-switch statistic, but we do not prove that limit or its value here.

\paragraph{Data and code availability.}
The accompanying reproducibility archive contains the C++ and Python source, the explicit witness and its coefficient certificate, the exact finite-state tests, raw ensemble data, and a command to reproduce all exact checks with an option to regenerate the numerical experiments. It requires no external research data. 

\paragraph{Generative AI disclosure (draft).}
Generative AI was used extensively to develop the mathematical arguments, write and test the code, and prepare the manuscript. The computational checks described above are reproducible internal checks, not independent human peer review. The responsible author must review the proofs, results, references, and disclosure before submission.


\small\begin{thebibliography}{99}
\setlength{\itemsep}{1pt}
\bibitem{langton}
C. G. Langton, Studying artificial life with cellular automata, \emph{Physica D} \textbf{22}, 120--149 (1986). \url{https://doi.org/10.1016/0167-2789(86)90237-X}.
\bibitem{chopard}
B. Chopard, A. Dupuis, A. Masselot and P. Luthi, Cellular automata and lattice Boltzmann techniques: An approach to model and simulate complex systems, \emph{Advances in Complex Systems} \textbf{5}, 103--246 (2002). \url{https://doi.org/10.1142/S0219525902000602}.
\bibitem{fates}
N. Fat\`es and V. Chevrier, How important are updating schemes in multi-agent systems? An illustration on a multi-turmite model, in \emph{Proceedings of the 9th International Conference on Autonomous Agents and Multiagent Systems} (AAMAS, 2010).
\bibitem{belgacem}
S. Belgacem and N. Fat\`es, Robustness of multi-agent models: The example of collaboration between turmites with synchronous and asynchronous updating, \emph{Complex Systems} \textbf{21}, 165 (2012). \url{https://doi.org/10.25088/ComplexSystems.21.3.165}.
\bibitem{hamann}
H. Hamann, T. Schmickl and K. Crailsheim, Thermodynamics of emergence: Langton's ant meets Boltzmann, in \emph{IEEE Symposium on Artificial Life}, 62--69 (2011). \url{https://doi.org/10.1109/ALIFE.2011.5954660}.
\bibitem{cohenwang}
E. G. D. Cohen and F. Wang, Novel phenomena in Lorentz lattice gases, \emph{Physica A} \textbf{219}, 56--87 (1995). \url{https://doi.org/10.1016/0378-4371(95)00176-8}.
\bibitem{ziff}
R. M. Ziff, X. P. Kong and E. G. D. Cohen, Lorentz lattice-gas and kinetic-walk model, \emph{Phys. Rev. A} \textbf{44}, 2410--2428 (1991). \url{https://doi.org/10.1103/PhysRevA.44.2410}.
\bibitem{kovchegov}
Y. Kovchegov, Russo's formula for Lorentz lattice gas model. \url{https://sites.science.oregonstate.edu/~kovchegy/web/papers/Lorentz.pdf}.
\bibitem{rechtman}
A. Rechtman and R. Rechtman, Equivalence of deterministic walks on regular lattices on the plane, \emph{Physica A} \textbf{466}, 69--78 (2017). \url{https://doi.org/10.1016/j.physa.2016.08.077}.
\bibitem{velocity} Companion manuscript, \emph{Exact velocity correlations and signed loop expansions in a multi-ant lattice gas at half filling}, revised draft (29 December 2026).
\bibitem{odonnell}
R. O'Donnell, \emph{Analysis of Boolean Functions}, Cambridge University Press (2014). \url{https://doi.org/10.1017/CBO9781139814782}.
\end{thebibliography}
\end{document}